\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,urlcolor=teal,citecolor=teal,linkcolor=teal]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{The necklace-or-pant garment number is thirteen}
\author{Daniel Cahill\thanks{Research portfolio:
\href{https://daniel-cahill.drakokorian.chatgpt.site/}{daniel-cahill.drakokorian.chatgpt.site}.
ORCID: \href{https://orcid.org/0009-0009-0829-9389}{0009-0009-0829-9389}.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Aichholzer, Bergold, Fink, Löffler, Schnider and Tkadlec ask for the least size
of a two-coloured planar point set that guarantees an empty monochromatic
necklace or pant. We prove that the answer is thirteen. The upper bound
reduces arbitrary real configurations to a small Boolean exclusion
certificate after normalizing the orientation signs at an extreme point.
We use the original authors' twelve-point example for sharpness. The
geometric reduction, complete certificate and exact all-cardinalities
statement are verified in Lean 4.
\end{abstract}

\section{Statement and geometric reduction}
A finite planar point set is in general position if its points are distinct and
no three are collinear. Each point has one of two colours. We use the strong
emptiness condition of \cite{garment}: no other input point, of either
colour, may be in the garment region. A necklace on four convexly positioned
vertices is the union of two triangles sharing a hull edge. A pant is a
simple nonconvex quadrilateral on three outer vertices and one interior
(reflex) vertex, divided into triangles by its internal diagonal. In each
case all four garment vertices have the same colour. A closed triangle
denotes its full nonnegative affine barycentric hull.
The previously established bounds are $13\le G(\{\mathrm{necklace},
\mathrm{pant}\})\le21$ \cite[Observation 4.1(c), Theorem 3.5, Table 1]{garment}.

\begin{theorem}
For every natural number $n$, the assertion that every two-coloured
$n$-point planar set in general position contains an empty monochromatic
necklace or pant is true if and only if $n\ge13$. In particular,
\[
G(\{\mathrm{necklace},\mathrm{pant}\})=13.
\]
\end{theorem}

\begin{lemma}
An empty monochromatic necklace or pant exists if and only if two distinct
empty monochromatic triangles share an edge.
\end{lemma}
\begin{proof}
A garment gives two such triangles: the fourth vertex is excluded from
the other triangle by convexity for a necklace, or by the opposite-side
condition for a pant. Strong emptiness excludes every other point.

Conversely, suppose $abc$ and $abd$ are empty monochromatic triangles.
If $c,d$ lie on the same side of $ab$, neither is in the other's triangle.
The line $ab$ supports their four-point hull, so neither $a$ nor $b$ is
inside the triangle of the other three. For example, a convex combination
of $b,c,d$ on the line $ab$ can only give $b$, as the coefficients of $c,d$
must vanish. The four points are convex and the union is a necklace.

If $c,d$ lie on opposite sides, the triangles' interiors are disjoint.
If the four points are nonconvex, the union is a pant. Otherwise the
diagonals $ab$ and $cd$ cross at
\[
p=\alpha c+\beta d=(1-t)a+tb,\qquad
\alpha,\beta>0,\ \alpha+\beta=1,\quad 0<t<1.
\]
Indeed the crossing of $cd$ with the line $ab$ is strictly between $a,b$:
otherwise one of $a,b$ is a convex combination of the other three.
Now $b,d$ are on the same side of $ac$ because
$\beta\det(a,c,d)=t\det(a,c,b)$, where $\det$ is the signed
doubled area. The union of $acb$ and $acd$ is contained in the original
union. To see the only nontrivial containment, take
$z=xa+yc+wd$ with nonnegative weights summing to one; substitute
$kp=k(1-t)a+ktb$ for $k\alpha c+k\beta d$, where
$k=\min(y/\alpha,w/\beta)$. At least one of the remaining $c,d$
coefficients is zero. Thus $z$ belongs to $abc$ or $abd$.
Hence the necklace using common edge $ac$ is empty.
\end{proof}

\section{Normalizing orientation signs}
\begin{lemma}
Every real thirteen-point configuration in general position can be
labelled $0,1,\ldots,12$ so that
\[
 \chi(0,i,j)=+1\quad(0<i<j),
\]
and for every $a<b<c<d$ the four signs
\[
 \chi(a,b,c),\ \chi(a,b,d),\ \chi(a,c,d),\ \chi(b,c,d)
\]
change sign at most once.
\end{lemma}
\begin{proof}
Write $\chi$ for the sign of the nonzero determinant of the ordered triple.
Apply a shear $(x,y)\mapsto(x+sy,y)$ making first coordinates distinct
(only finitely many $s$ are excluded). It preserves all determinant signs.
Choose $p$ with minimum first coordinate and label it $0$. For every other
point $q$ write $h_q=x_q-x_p>0$ and $u_q=(y_q-y_p)/h_q$ in these
coordinates. The $u_q$ are distinct, since no three points are collinear,
and we order the remaining labels by increasing $u_q$.
The pivot sign is positive since
$\det(p,q,r)=h_qh_r(u_r-u_q)$.

The projective coordinates $z_q=(u_q,1/h_q)$, for $q\ne p$, have strictly
increasing first coordinates. Direct expansion gives
\[
 h_qh_rh_v\det(z_q,z_r,z_v)=\det(q,r,v),
\]
so the orientation signs are unchanged for triples not containing $p$.
For four points with increasing first coordinates, let $X,Y,Z$ be the
slopes of the three consecutive intervals, respectively. All longer
slopes are positive weighted means of consecutive slopes. The first
and last triple signs are respectively the signs of $Y-X$ and $Z-Y$.
If both are positive, $X<Y<Z$ and all four signs are positive.
If both are negative, all four signs are negative. If the endpoint
signs are positive and negative, three changes would require the
intermediate signs negative and positive. That means $s_{bd}<X$ and
$Z>s_{ac}$, where $s_{ij}$ is the slope of $ij$. Since $s_{bd}$ is a
weighted mean of $Y,Z$ and $Y>X$, we must have $Z<X$; but $s_{ac}$
is a weighted mean of $X,Y$, hence $s_{ac}>X$, a contradiction.
The reflected case is identical after negating all slopes.
For a quadruple containing the pivot its first three signs are positive.
\end{proof}

\section{A finite exclusion certificate}
Assume that a thirteen-point configuration has no garment. Use the
normalized labels of the preceding lemma. Interchanging the colours,
if necessary, we may suppose that vertex $0$ has colour $1$.
For each increasing triple $T=(a,b,c)$ assign an orientation variable
$w_T$; use alternating parity when the ordering differs. Assign a colour
variable $C_i$ for each vertex. Write $I_{T,q}$ for the proposition that a
nonvertex $q$ lies in the closed triangle $T$, and $A_T$ for the proposition
that $T$ is monochromatic and empty. There are $286+13+2860+286=3445$
Boolean variables, with the following necessary clauses:
\begin{enumerate}
\item Positive pivot orientations; for each increasing quadruple,
exclude each four-sign pattern with more than one change.
\item $C_0$ is true.
\item For each $I_{T,q}$ and each oriented edge determinant of $T$
against $q$, whose orientation literal is $l$, impose
$\neg I_{T,q}\vee\neg w_T\vee l$ and
$\neg I_{T,q}\vee w_T\vee\neg l$. These follow from nonnegative
barycentric weights and general position.
\item For each $T$ and each colour, impose the clause saying that
if all three vertices have that colour and all ten $I_{T,q}$ are
false, then $A_T$ is true.
\item For distinct triangles $T,U$ sharing an edge, impose
$\neg A_T\vee\neg A_U$, by Lemma 1.
\end{enumerate}
All conditions are necessary, not asserted sufficient to realize a
planar order type. In particular no stretchability assumption is needed.

After removing duplicate clauses the formula has 27,809 clauses.
Its unsatisfiability is certified by an explicit positive-hint
reverse-unit-propagation (RUP) derivation with 24,326 additions,
ending in the empty clause. The supplied preprocessing tool removes
unused input clauses and dispensable hints, giving 16,484 needed
input clauses and 471,774 unit reasons. For each candidate clause
$D$ the checker assumes its literals false. Each reason is an earlier
clause whose literals other than a chosen literal $l$ are already
false, which forces $l$ true and allows appending $\neg l$ to the
false-literal set. The last earlier clause is entirely false.
Thus $D$ must be true under every valuation satisfying the earlier
clauses. Induction over the 40,810 rows proves unsatisfiability of the
needed input clauses. The supplied Lean checker verifies each typed
input clause against the mathematically proved necessary families,
all earlier references and exact false-literal set inclusions, and the final empty
clause. No external solver result is used as a proof premise.

This excludes every actual normalized real thirteen-point counterexample.
The use of SAT with orientation variables and containment tests is a
prior technique, see Scheucher \cite{scheucher}, Heule--Scheucher
\cite{heule} and the Lean verification of the empty-hexagon theorem
by Subercaseaux et al. \cite{subercaseaux}. The result here concerns
the different, two-coloured garment problem.

\section{Sharpness and all larger sizes}
The original authors' twelve-point lower construction \cite{garment}
(\href{https://github.com/N-Coder/garment-numbers-colored-point-sets/blob/07eea30525e0df01c2abf469380495362684ae40/data/n12_c2_no_mc_necklace_pant.csv}{supplied CSV, immutable revision})
is given below, with colour $0$ or $1$.
\[
\begin{array}{rrrr}
(812,398,1)&(460,442,0)&(766,329,0)&(151,781,0)\\
(360,198,0)&(75,33,1)&(383,593,1)&(464,290,1)\\
(753,237,1)&(884,455,0)&(873,141,0)&(957,499,1)
\end{array}
\]
Exact integer determinants show general position. With the labels $0$
through $11$ in displayed row-major order, the only empty monochromatic
triangles are $(0,8,11),(1,3,4),(2,9,10),(5,6,7)$; they are edge-disjoint.
The supplied Lean proof checks the lower construction directly over all
quadruples by exact integer arithmetic and proves the bridge to real
triangle containment. Lemma 1 gives failure of the guarantee at twelve.

For any $m\le n$, a guarantee at $m$ implies one at $n$. Choose a generic
linear projection, with distinct values, and retain its $m$ lowest points.
All deleted points have projection strictly greater than every retained
point; convex combinations of retained points cannot contain a deleted
point. Thus a strongly empty garment in that subset remains empty in the
original set. The zero-point guarantee is false. The thirteen-point
upper bound and twelve-point lower construction consequently give the
exact all-cardinalities assertion.

\section{Formal verification and reproduction}
The endpoint \texttt{Garment.original\_G13} states
\texttt{Guarantee n \(\leftrightarrow\) 13 \(\le\) n}
for every natural $n$. The predicate quantifies over all injective maps
$\operatorname{Fin}(n)\to\mathbb R^2$ in general position and all
two-colourings; the garment region is the union of the two literal
closed affine triangles. Separate endpoints verify the actual lower
configuration, monotonic extension, and the direct
unsatisfiability certificate. The project pins Lean 4.19.0 and Mathlib
commit \texttt{c44e0c8ee63ca1664509\allowbreak{}22a373c7409c5d26b00b}. The complete pinned owner source build checked 159 modules (including 139 theorem-DAG modules) with \texttt{--trust=0}. All 337 distinct audited declarations depend only on Lean's standard \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}, or no axioms. See the included source-only replay instructions and audit logs. The packed
certificate data are decoded and verified inside Lean. Dense signed literal
bit positions are mapped to the semantic atoms; a reason clause is
checked to be contained in the known-false set together with its chosen
literal. Each named clause theorem has a local checked RUP derivation
whose proof arguments are the actual previously established clause
theorems; no global solver result is assumed. Finite
certificate checks use kernel reduction, not native or unchecked
computation.

\paragraph{Attribution and disclosure.}
The original question, bounds and twelve-point witness belong to
Aichholzer et al. Earlier methods for geometric SAT and formal checking
are credited above. AI assistance was used in proof development,
computer checking, drafting and formalization. No other garment number
or novelty of the generic SAT method is claimed.

\end{document}